\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=1.04in,bottom=1.04in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\definecolor{accent}{gray}{0.16}
\definecolor{ink}{gray}{0.075}
\definecolor{slate}{gray}{0.32}
\definecolor{rulegray}{gray}{0.68}
\usepackage[pdfencoding=auto,psdextra,colorlinks,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={Thirteen independent products from one 5 x 5 matrix multiplication},
pdfauthor={AI-generated research for George Vengrovski},pdfsubject={Tensor subrank and exact restrictions}}
\makeatletter
\def\ps@paper{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\color{ink}\bfseries
Exact subrank at side five\hfil\mdseries\color{accent}\nouppermark}\vskip5pt{\color{rulegray}\hrule height .45pt}}}
\def\@oddfoot{\vbox{{\color{rulegray}\hrule height .45pt}\vskip7pt\hbox to\textwidth{\sffamily\footnotesize\color{slate}George Vengrovski\quad\textperiodcentered\quad December 2026\hfil\color{ink}\bfseries\thepage}}}
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\def\ps@firstpage{\ps@paper\def\@oddhead{}}
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.65ex plus -.4ex minus -.2ex}{1.22ex plus .3ex}{\large\sffamily\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -.3ex minus -.2ex}{.88ex plus .2ex}{\normalsize\sffamily\bfseries\color{accent}}}
\makeatother
\newcommand{\nouppermark}{\rightmark}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}

\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{reversepath}{gray}{0.40}
\newcommand{\YYo}[1]{\YY_0[#1]}
\newcommand{\notes}[1]{\noindent{\sffamily\small\color{slate}#1}\par}
\begin{document}
\thispagestyle{firstpage}
\noindent{\sffamily\bfseries\small\color{accent} ALGEBRAIC COMPLEXITY \quad / \quad RESEARCH NOTE}\par
\vspace{11pt}
\noindent{\sffamily\bfseries\color{ink}\fontsize{23}{27}\selectfont
Thirteen independent products from\\one \(5\times5\) matrix multiplication\par}
\vspace{8pt}
\notes{George Vengrovski\quad\textperiodcentered\quad Submitting contributor\quad\textperiodcentered\quad AI-generated work}
\bigskip

\noindent\textbf{Abstract.}
One \(5\times5\) matrix multiplication can recover exactly thirteen
independent scalar products by linear encoding and readout over every
field. Restricting the maps to scaled matrix units gives exactly twelve.
This is the smallest square size at which the two maxima differ.
The construction uses an antipodal shift on a six-cycle acting on a
five-dimensional quotient. To exclude fourteen products, we bound
the dimension of a family of maps with prescribed image and analyze
the equality cases. Both maxima are formally verified in Lean.

\section{Which products can one recover?}
Fix a field \(\F\). Given two lists \(x,y\in\F^n\), ask whether linear maps
\(X,Y:\F^n\to M_5(\F)\) and \(L:M_5(\F)\to\F^n\) can satisfy
\[
       L\bigl(X(x)Y(y)\bigr)=(x_1y_1,\ldots,x_ny_n)
       \qquad\text{for all }x,y.
\]
The largest such \(n\) is \(Q_5=Q(\langle5,5,5\rangle)\). Requiring
each input basis vector to go to a scaled matrix unit and each output
coordinate to read a scaled entry defines the standard-coordinate
monomial subrank \(Q_5^{\rm mon}\).

\begin{theorem}\label{main}
For every field \(\F\), \(\ Q_5=13\) and \(\ Q_5^{\rm mon}=12\).
\end{theorem}

\noindent
The trace pairing on opposite matrix spaces is perfect, since opposite
matrix units pair to one. Therefore we can write \(L(M)_k=\tr(MZ_k)\).
Writing \(X_i,Y_j\) for the input basis images, the problem is to arrange
\begin{equation}\label{eq:trace}
     \tr(X_iY_jZ_k)=\begin{cases}1&i=j=k,\\0&\text{otherwise}.\end{cases}
\end{equation}
We call an index a \emph{label}. Each of the three lists of matrices is
linearly independent, as one sees by fixing the other two indices equal.
Deleting the same labels on all three sides preserves~\eqref{eq:trace}.

\para{Context}
Kopparty, Moshkovitz and Zuiddam~\cite[\S9]{KMZ} ask for the exact
subrank of matrix multiplication. The preceding note~\cite{V} gives
\(12\le Q_5\le14\) and the exact values \(1,2,6,9\) at sides one
through four. We determine the next value. The construction and upper
bound below are self-contained. The general question remains open.

\para{Why the distinction matters}
In the coordinate model we seek edge-disjoint triangles in a tripartite
graph whose union has no other triangles. Our thirteenth label uses an
invertible matrix in each factor. Side five is the smallest square side
where general linear maps improve on the coordinate model, as we
explain in Section~\ref{sec:coordinate}.

\newpage
\section{A construction on six vertices}
Number the vertices by \(\mathbb Z/6\mathbb Z\). In the quotient
\[
       V=\F^6/\langle e_0+e_1+\cdots+e_5\rangle
\]
let \(a_i\) be the class of \(e_i\) and let \(D a_i=a_{i+3}\). The
permutation upstairs has trace zero and fixes the line we removed.
Trace additivity gives \(\tr D=-1\), even in characteristics two and three.

For a direction \(d\in\{+1,-1\}\), put
\[
       \beta_{i,d}=e_i^*-e_{i+d}^*,\qquad R_{i,d}=a_i\beta_{i,d}.
\]
The difference functional kills the constant line, so it descends to \(V\).
The directions specify two different neighbours in the index set, even
when \(1=-1\) in \(\F\). Use one label for each directed edge and one
extra label \(\star\). The three maps for each label are
\begin{equation}\label{eq:witness}
\begin{array}{c|ccc}
 \text{label}&X&Y&Z\\ \hline
 (i,d)&-D R_{i,d}&R_{i+d,d}&R_{i+2d,d}\\
 \star&-D&I&I .
\end{array}
\end{equation}

\begin{center}
\begin{minipage}[c]{.37\linewidth}\centering
\begin{tikzpicture}[scale=1.05, every node/.style={font=\sffamily\small}]
  \foreach \i in {0,1,2,3,4,5}
    \coordinate (v\i) at ({180-60*\i}:1.5);
  \draw[dashed,slate] (v0)--(v3) node[midway,fill=white,inner sep=3pt] {\(D\)};
  \foreach \a/\b in {0/1,1/2,2/3}
     \draw[accent,line width=1.35pt,-{Stealth[length=2.1mm]},shorten <=8pt,shorten >=8pt] (v\a)--(v\b);
  \foreach \a/\b in {0/5,5/4,4/3}
     \draw[reversepath,dash pattern=on 4pt off 1.8pt,line width=1.35pt,-{Stealth[length=2.1mm]},shorten <=8pt,shorten >=8pt] (v\a)--(v\b);
  \foreach \i in {0,1,2,3,4,5}
    \node[draw=rulegray,circle,fill=white,text=ink,inner sep=1pt,minimum size=15pt] at (v\i) {\i};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.59\linewidth}
\small\textbf{The two paths from 0 to 3.}
With at most three moves, the only ways to the antipode are
\(\color{accent}0\to1\to2\to3\) and
\(\color{reversepath}0\to5\to4\to3\). A stationary step or a change of
direction makes the target unreachable.
\end{minipage}
\end{center}

\noindent
To check~\eqref{eq:trace}, remove the common prefactor \(-1\) and omit
identity factors. If \(m\ge1\) edge operators remain, contraction gives
\[
 \tr(D R_{i_1,d_1}\cdots R_{i_m,d_m})
   =\prod_{s=1}^{m}\beta_{i_s,d_s}(a_{i_{s+1}}),
 \qquad i_{m+1}=i_1+3 .
\]
A nonzero factor permits staying at \(i_s\) or moving to \(i_s+d_s\).
The distance to the antipode forces \(m=3\) and all three moves in
one direction. By~\eqref{eq:witness} this is exactly the case of three
equal edge labels. Each move contributes \(-1\), giving \(1\) after
the prefactor. For three stars the answer is \(-\tr D=1\).

\para{Related operators}
Over \(\mathbb R\) identify the \(a_i\) with the unit-length vertices
\(w_i\) of a regular simplex centered at zero. Since distinct vertices
have inner product \(-1/5\), one has \(R_{i,d}=\frac56 w_i(w_i-w_{i+d})^{\mathsf T}\).
The formulas of Grochow and Moore in~\cite[eq.~(36)]{GM} and
\cite[Thm.~2.1, eq.~(4)]{GM2} use these operators up to scaling in a
tensor rank decomposition. Here the antipodal
shift selects exactly the desired mixed contractions.

\newpage
\section{How fourteen labels constrain subspaces}
Assume for contradiction that~\eqref{eq:trace} holds for fourteen labels.
Let \(A,B,C\) be five-dimensional spaces and write
\[
 X_i:B\to A,\qquad Y_i:C\to B,\qquad Z_i:A\to C .
\]
Write \(\XX,\YY,\ZZ\) for the respective spans, with coordinates
\(x_i,y_i,z_i\) in the indicated bases. For \(X\in\XX,Y\in\YY,Z\in\ZZ\)
we have \(\tr(XYZ)=\sum_i x_i y_i z_i\). We may cyclically permute
the three spaces, or reverse the cycle and dualize all three maps.
This lets us use every bound both for images and for row spaces.

For \(D\subseteq A\) and \(T\subseteq C\) linear subspaces, put
\[
 \XX[D]=\{X\in\XX:\operatorname{im}X\subseteq D\},\qquad
 \YYo{T}=\{Y\in\YY:Y|_T=0\}.
\]
An index is \emph{active} on a subspace if its coordinate is nonzero
somewhere on that subspace. There are at least as many active indices
as the dimension of the subspace.

\begin{lemma}[Recovery]\label{lem:rec}
If \(Z_iD\subseteq T\) for every \(i\), then
\(\dim\XX[D]\le(\dim D)(\dim T)\).
\end{lemma}
\begin{proof}
For each active \(i\) choose \(X\in\XX[D]\) with \(x_i\ne0\). The
restriction \(Z|_D\) determines \(\tr(ZXY_i)=z_i x_i\), hence \(z_i\).
These coordinates are independent on \(\ZZ\) and the restriction takes
values in \(\Hom(D,T)\).
\end{proof}

\begin{lemma}[One projection]\label{lem:step}
Fix \(i\). Project \(Z_i|_D\) to \(C/T\), obtaining a map \(P\) of
rank \(h\). Set \(D'=\ker P\subseteq D\) and \(T'=T+Z_iD\). Then
\begin{align*}
 a&=\dim\XX[D]-\dim\XX[D'],&
 b&=\dim\YYo{T}-\dim\YYo{T'}
\end{align*}
satisfy \(a+b\le 5h+1\).
\end{lemma}
\begin{proof}
Factor \(P=JR\) through an \(h\)-space \(H\), with \(R\) onto and
\(J\) injective. For \(X\in\XX[D]\) and \(Y\in\YYo{T}\), view \(Y\)
as acting on \(C/T\). The measurement \(X\mapsto RX\) has kernel \(\XX[D']\).
The measurement \(Y\mapsto YJ\) has kernel \(\YYo{T'}\), since
\(\operatorname{im}J=T'/T\). Their images therefore have dimensions
\(a,b\). The trace pairing between these images pulls back to
\(\tr(XYZ_i)=x_i y_i\), of rank at most one. Surjectivity onto the
images preserves this rank. Thus at least \(a-1\) dimensions in the first
subspace annihilate the second. They fit in a \((5h-b)\)-space by
the perfect trace pairing between \(\Hom(B,H)\) and \(\Hom(H,B)\).
\end{proof}

\begin{proposition}\label{prop:bd}
For \(d=\dim D\), we have \(\dim\XX[D]\le3d\).
\end{proposition}
\begin{proof}
Choose a counterexample of minimum dimension \(d\). Starting at \(T=0\),
adjoin \(Z_iD\) for each \(i\) in turn. At a positive increment \(h\), we have
\(\dim D'=d-h\), so minimality gives
\[
 a\ge (3d+1)-3(d-h)=3h+1.
\]
Hence \(b\le2h\) by Lemma~\ref{lem:step}. Zero increments have \(b=0\).
Summing these losses in \(\dim\YYo{T}\), the final
\(t=\dim T\) satisfies \(\dim\YYo{T}\ge14-2t\). Lemma~\ref{lem:rec}
gives \(dt>3d\), hence \(t\ge4\). But \(14-2t>5(5-t)\), the
dimension of all maps killing \(T\).
\end{proof}

\newpage
\section{Rectangles and full lines}
Measuring \(s\) independent rows of a family means mapping \(X\) to
\((\alpha_1 X,\ldots,\alpha_s X)\). The kernel has image in a fixed
\((5-s)\)-space, so the measurement has rank at least \(3s-1\) by
Proposition~\ref{prop:bd}. The same bound holds for columns.

Suppose \(\XX\) contains the full rectangle \(U\otimes K\) spanned by
maps \(v\beta\) with \(v\in U\subseteq A,\ \beta\in K\subseteq B^*\).
Let \(I\) be its active index set, \(m=|I|\), and put
\[
       P=\Span(K\YY)\subseteq C^*,\qquad
       T=\Span(\ZZ U)\subseteq C .
\]
The pure tensors span the rectangle. Hence for each \(i\in I\) we may
choose \(v_i\in U,\ \beta_i\in K\) with \(x_i(v_i\beta_i)\ne0\).
The choices may differ from one index to the next. The mixed tensor
\(v_j\beta_i\) still lies in the rectangle, so the matrix
\[
      \bigl((\beta_i Y_i)(Z_j v_j)\bigr)_{i,j\in I}
          =\bigl(\tr(v_j\beta_iY_iZ_j)\bigr)_{i,j\in I}
\]
is diagonal with nonzero diagonal. In particular
\begin{equation}\label{eq:box}
     (\dim U)(\dim K)\le m\le\min(\dim P,\dim T)\le 5.
\end{equation}
The compression of \(Y\) to \(K\times T\) records the bilinear form
\((\beta,t)\mapsto\beta Yt\). This linear measurement has rank \(m\).
Indeed, a spanning list of its entries is
\[
              \beta YZ_jv=x_j(v\beta)y_j
              \qquad(v\in U,\ \beta\in K).
\]
Each \(j\in I\) detects \(y_j\) for some choice of \(v,\beta\), and
each \(j\notin I\) gives zero. Similarly the compression of \(Z\)
to \(P\times U\) has rank \(m\).

\begin{lemma}\label{lem:box}
No family contains a full \(2\times2\) rectangle.
\end{lemma}
\begin{proof}
If \(m=4\) and \(T=C\), the two rows of \(Y\) in \(K\) would have rank
four, below five. Similarly \(P\ne C^*\). Then both spaces have dimension
four and pair perfectly by the displayed diagonal matrix. Restriction
of \(P\) to \(T\) is injective, again giving rank four for the two rows.

Thus \(m=5\), with \(P,T\) full. For the nine labels outside \(I\),
\(\operatorname{im}Y_j\subseteq K^\perp\) and \(Z_j U=0\). Compress \(X_j\)
to a map \(K^\perp\to A/U\), corestrict \(Y_j\) and factor \(Z_j\)
through \(A/U\). The products \(Z_k X_i Y_j\) on \(C\) are unchanged
for these labels. The nine compressed \(X_i\) are independent and
therefore fill this entire \(3\times3\) rectangle. The diagonal test
in~\eqref{eq:box}, which only uses the dimension of the third space
for its upper bound, would give \(9\le\dim C=5\).
\end{proof}

\para{A full line}
Call \(\F v\subseteq A\) full if \(\dim\XX[\F v]=3\). In this case
\(\XX[\F v]=v\otimes K\) with \(\dim K=3\). For a basis \(\mathcal B_K\) of \(K\), writing \(t=\dim T\), we get
\[
 3\le m\le t,\qquad
 8\le\rank\bigl(Y\mapsto(\beta Y)_{\beta\in\mathcal B_K}\bigr)\le m+3(5-t)\le15-2t.
\]
The upper bound adds at most three entries per column outside \(T\).
Hence \(m=t=3\). The rectangle equals the coordinate space on \(I\).
Write \(X_i=v\beta_i\) for \(i\in I\). In the bases \((\beta_i)\) of
\(K\) and \((Z_i v)\) of \(T\), the compression of \(Y\) is diagonal
with entries \(y_i\).

\newpage
\section{Equality in the dimension bound}

\begin{lemma}\label{lem:one}
Each family has at most one full image line.
\end{lemma}
\begin{proof}
Suppose two distinct lines yield the data \(K,T,I\) and \(K',T',I'\)
just described. Their coordinate spaces intersect trivially, so the
triples \(I,I'\) are disjoint. Let
\[
      p=\dim(K\cap K'),\qquad q=\dim(T\cap T').
\]
Both are positive. Each evaluation on the common \(p\times q\)
rectangle vanishes on \(\YY\), since it is supported on both \(I\)
and \(I'\). In the first diagonal compression take \(y_i=1\) throughout
\(I\). This gives a perfect pairing on \(K\times T\) under which the
two common subspaces are orthogonal, so \(p+q\le3\). Thus
\[
                      (p,q)\in\{(1,1),(2,1),(1,2)\}.
\]

Each diagonal compression imposes six independent off-diagonal zero
conditions on \(Y\). The two sets span at least \(12-pq\) dimensions, since
their ambient rectangles in the dual matrix space intersect in
\((K\cap K')\otimes(T\cap T')\), as one sees by extending bases of
the intersections to bases adapted to each pair of spaces.

If \(p=q=1\), this exhausts the eleven-dimensional annihilator of \(\YY\).
All maps killing \(T'\) with image in \(K^\perp\) satisfy both sets of
conditions. Thus \(\YY\) contains a full \(2\times2\) rectangle, contrary
to Lemma~\ref{lem:box}. If \(p=2,\ q=1\), at most one further equation
is available. All five dimensions of maps into the line \((K+K')^\perp\)
satisfy both sets. At least four survive, contrary to
Proposition~\ref{prop:bd}. The case \(p=1,\ q=2\) follows by duality.
\end{proof}

\begin{proposition}\label{prop:strict}
If \(\dim\XX[D]=3\dim D\), then \(\dim D\le1\).
\end{proposition}
\begin{proof}
Choose such a \(D\) of smallest dimension \(d\ge2\). If there exists
\(T\subseteq C\) of dimension one or two with
\(\dim\YYo{T}=3(5-\dim T)\), choose one. Otherwise set \(T=0\).

Apply Lemma~\ref{lem:step} to each label. We have \(a\ge3h\) by
Proposition~\ref{prop:bd}, and \(b\ge3h\) if \(T\ne0\). If \(T=0\),
we have \(b\ge3h-1\), improved to \(b\ge3h\) at \(h=1,2\) by the
choice of \(T\). At \(h=2\) this would give \(a+b\ge12>11\).
For \(h\ge3\) we would have \(a+b\ge6h-1>5h+1\).
Thus every nonzero projection has \(h=1\) and \(a=b=3\).

At least one projection is nonzero, since otherwise Lemma~\ref{lem:rec}
gives \(3d\le2d\). Its kernel \(D'\) has dimension \(d-1\) and
\(\dim\XX[D']=3(d-1)\). By minimality \(d=2\), so \(D'\) is a full
line. Every other nonzero projection has the same kernel by
Lemma~\ref{lem:one}. Thus every \(Z_i\) sends \(D'\) into \(T\), and
Lemma~\ref{lem:rec} now gives \(3\le\dim T\le2\).
\end{proof}

\noindent In particular, measuring any \(s=1,2,3\) independent rows
or columns has rank at least \(3s\). Indeed the kernel is supported
on a \((5-s)\)-space, and the previous upper bound on its dimension is
now strict.

\newpage
\section{The contradiction at fourteen}
Apply Lemma~\ref{lem:step} with \(D=A\) and \(T=0\). Then \(h=\rank Z_i\).
The two dimensions \(a,b\) are measurement ranks for \(h\) independent
rows of \(\XX\) and \(h\) independent columns of \(\YY\). The bounds
from Propositions~\ref{prop:bd} and~\ref{prop:strict} give
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\(h\) & 1 & 2 & 3 & 4 & 5\\ \midrule
Lower bound on \(a+b\) & 6 & 12 & 18 & 22 & 28\\
Upper bound \(5h+1\) & 6 & 11 & 16 & 21 & 26\\
\bottomrule
\end{tabular}
\end{center}
Since \(Z_i\ne0\), every \(Z_i\) has rank one. Write \(Z_i=c_i\alpha_i\)
with \(c_i\in C,\ \alpha_i\in A^*\). Equality at \(h=1\) forces
\(\dim(\alpha_i\XX)=3\). The \(\alpha_i\) span \(A^*\), since otherwise
every \(Z_i\) would kill a common nonzero vector, contradicting the
one-column bound for \(\ZZ\).

\para{How a label can use the basis rows}
Select a basis \(b_1,\ldots,b_5\) from the \(\alpha_i\) and put
\(K_j=b_j\XX\). These are three-spaces. Fix a label \(i\), write
\(\alpha_i=\sum_{j\in J}\lambda_j b_j\) with all indicated coefficients
nonzero, and set \(s=|J|\). We claim
\begin{equation}\label{eq:same}
                      K_j=\alpha_i\XX\qquad (j\in J).
\end{equation}
In the external direct sum \(W=\bigoplus_{j\in J}K_j\) the measured
tuples \((b_j X)_{j\in J}\) have dimension at least \(3s-1\).
The weighted sum with coefficients \(\lambda_j\) takes these tuples
onto \(\alpha_i\XX\), a three-space. The tuples have codimension at
most one in \(W\), so the image of all of \(W\), which is
\(\sum_{j\in J}K_j\), has dimension at most four.

Choose a nonzero \(u\in B\) annihilated by this sum. The vectors
\(Xu\) lie in the common kernel of the \(s\) basis rows in \(J\).
The column bound gives \(3\le\dim(\XX u)\le5-s\), so \(s\le2\).
Now the improved row bound gives all \(3s\) dimensions of \(W\).
Thus \(\sum_{j\in J}K_j=\alpha_i\XX\), proving~\eqref{eq:same}.

\para{Five positions require fifteen labels}
Let \(v_j\in A\) be dual to the \(b_j\). A label \(i\) uses position \(j\)
when its coefficient at \(b_j\) is nonzero, equivalently \(Z_i v_j\ne0\).
The measurement \(Z\mapsto Z v_j\) has rank at least three, so at
least three labels use position \(j\). Similarly at least six labels use
one or both positions in any pair, by the two-column bound.
If a label used two positions,~\eqref{eq:same} would make their
\(K_j\)'s equal to some \(K\). For all six or more labels using either
position, \(\alpha_i\XX=K\).

The corresponding \(c_i\)'s would be independent. Indeed, for each such
\(j\) put \(\beta=\alpha_jX_j\). Then \(\beta Y_j c_j=1\). For any other
such \(i\), write \(\beta=\alpha_i X\) with \(X\in\XX\). This gives
\(\beta Y_j c_i=\tr(X Y_j Z_i)=0\). Six independent vectors cannot fit in
\(C\). Thus the five positions use disjoint sets of at least three labels,
giving \(14\ge15\). This proves \(Q_5\le13\).

\newpage
\section{The coordinate maximum}\label{sec:coordinate}
A diagonal of scaled matrix units amounts to triples \((a_i,b_i,c_i)\)
whose three factors use positions \((a_i,b_i),(b_i,c_i),(c_i,a_i)\)
in trace order. The diagonal terms force these alignments and nonzero
scalars. The remaining requirement is
\[
  b_i=b_j,\quad a_i=a_k,\quad c_j=c_k\quad\Longrightarrow\quad i=j=k .
\]
This is the Blackburn partial Latin square condition~\cite{W}.
To obtain twelve labels, choose a derangement \(\pi\) of
\(\{1,2,3,4\}\) and take
\[
      (0,i,i),\qquad (i,0,i),\qquad(i,\pi(i),0)
                    \qquad(1\le i\le4).
\]
In the graph on the three index sets, an edge records a retained pair
of positions. A triangle with a zero has its other two entries fixed by
one of the displayed matchings. A triangle without a zero would require
\(\pi(i)=i\). Thus no unwanted triangle occurs.

\begin{center}
\begin{minipage}[c]{.43\linewidth}\centering
\begin{tikzpicture}[x=.507cm,y=-.507cm,every node/.style={font=\sffamily\footnotesize}]
 \fill[accent!9] (1,1) rectangle (5,5);
 \foreach \i in {0,...,5}
   \draw[rulegray,line width=.45pt] (0,\i)--(5,\i) (\i,0)--(\i,5);
 \foreach \j in {0,...,4}{
    \node[slate] at (\j+.5,-.48) {\j};
    \node[slate] at (-.48,\j+.5) {\j};}
 \foreach \j/\s in {1/2,2/3,3/4,4/1}{
    \node[ink] at (\j+.5,.5) {\j};
    \node[ink] at (.5,\j+.5) {\j};
    \node[accent,font=\sffamily\footnotesize\bfseries] at (\s+.5,\j+.5) {0};}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.54\linewidth}
\small\textbf{Twelve entries.}
With \(\pi=(1\,2\,3\,4)\), the cell in row \(a\) and column \(b\)
contains the symbol \(c\) of a chosen triple. The four zeros in the
shaded square avoid its main diagonal. Each of the other eight entries
lies in row zero or column zero.
\end{minipage}
\end{center}

\para{Why thirteen entries cannot work}
Each row \(a\) is a matching on the \(5\times5\) board of columns \(b\)
and symbols \(c\). Its endpoint rectangle consists of its used columns
times its used symbols. No other row can use a cell in that rectangle,
since it would complete an extra triangle. A row of size five excludes
all other rows. A row of size four leaves a cross on which any matching
has at most two edges, for a total of at most \(4+4\cdot2=12\).

Otherwise thirteen entries require three rows \(A,B,C\) of size three.
For any two, let \(p,q\) count the common columns and common symbols.
Both are positive and \(p+q\le3\), since common columns cannot carry
common symbols. Hence the two rectangles meet in at most two cells.

If all three pairwise overlaps have size two, two have the same type.
After relabeling and possibly exchanging columns and symbols, \(A\)
meets each of \(B,C\) in one column and two symbols. Both \(B,C\) use
the two columns outside \(A\). In each, those columns carry the two
symbols shared with \(A\). Two pairs from three symbols must intersect,
so a column common to \(B,C\) carries a symbol common to \(B,C\),
a contradiction. The union of the three rectangles thus covers at least
\(27-2-2-1=22\) cells. At most three more edges fit, giving at most
twelve. This completes Theorem~\ref{main}.\hfill\(\square\)

\para{Smallest square side with a gap}
At sides one and two, diagonal entries give one and two products.
At sides three and four the derangement construction above, using two
and three nonzero indices respectively, gives six and nine products
as in~\cite[eq.~(4)]{W}. These attain the unrestricted values
from~\cite{V}. Thus five is the smallest square side with a strict
separation in the standard coordinates.

\newpage
\section*{Verification and provenance}
\markright{Verification and provenance}
\para{Checking the construction}
Use the basis \(a_0,\ldots,a_4\) of \(V\), with
\(a_5=-\sum_{i=0}^4a_i\). The \(j\)-th column of \(D\) is \(a_{j+3}\)
and the \(j\)-th entry of \(\beta_{i,d}\) is
\([j=i]-[j=i+d]\), with indices read modulo six. This gives the
thirty-nine matrices of~\eqref{eq:witness} with entries in
\(\{0,1,-1\}\). For instance the edge \((0,+1)\) gives
\[
  X=-a_3(e_0^*-e_1^*),\quad Y=a_1(e_1^*-e_2^*),\quad
  Z=a_2(e_2^*-e_3^*).
\]
The package contains the matrices in trace order. The Python checker
reconstructs them and multiplies them over \(\mathbb Z\).
All \(2{,}197\) coefficients agree, with thirteen ones on the diagonal
and \(2{,}184\) zeros elsewhere. This verifies the lower bound in any
characteristic. The mathematical upper bound requires no search.

\para{Formal statement}
The \href{https://github.com/georgevenven/open-math-agents/tree/exact-subrank-five/exact-subrank-five}{\textbf{Lean proof and reproducible checks}} establish Theorem~\ref{main}. The
entry point is \texttt{FiveByFive.main} in \href{https://github.com/georgevenven/open-math-agents/blob/exact-subrank-five/exact-subrank-five/lean/FiveExact.lean}{\texttt{FiveExact.lean}}.
Its first conjunct quantifies over two linear encoders and a linear
decoder, with equality on every input. Its second permits independent
positions and scalars for all three matrix units at each label.
The proof derives the necessary alignment of their positions.

For the third family the formal witness stores \(W_k=Z_k^{\mathsf T}\),
where \(Z_k\) is the matrix in the data file. Thus
\[
  \operatorname{read}(W_k,M)=\sum_{a,b}M_{ab}(W_k)_{ab}=\tr(MZ_k).
\]
The lower bound is checked by integer computation in the kernel, then mapped into the
field. The unrestricted upper bound and the coordinate maximum are
separate deductive proofs. Only the standard Lean axioms of
propositional extensionality, choice and quotient soundness occur.

\para{Disclosure}
AI systems carried out the mathematical research, drafting, proof
formalization and independent review passes for George Vengrovski.
No human verification or claim of priority is reported.

\begingroup
\small
\setlength{\parskip}{0pt}

\endgroup

\begin{thebibliography}{KMZ}
\setlength{\itemsep}{1.5pt}
\bibitem[GM]{GM} J.~A. Grochow and C. Moore.
\href{https://arxiv.org/abs/1612.01527}{Matrix multiplication algorithms from group orbits}.
arXiv:1612.01527, 2016.
\bibitem[GM2]{GM2} J.~A. Grochow and C. Moore.
\href{https://arxiv.org/abs/1708.09398}{Designing Strassen's algorithm}.
arXiv:1708.09398, 2017.
\bibitem[KMZ]{KMZ} S. Kopparty, G. Moshkovitz and J. Zuiddam.
\href{https://arxiv.org/abs/2002.09472}{Geometric rank of tensors and subrank of matrix multiplication}.
\emph{Discrete Analysis} (2023), Paper 1.
\bibitem[V]{V} G. Vengrovski.
\href{https://hexagonmath.org/2612.04515v1}{A quadratic bound for the exact subrank of matrix multiplication}.
Hexagon 2612.04515v1, 2026.
\bibitem[W]{W} I.~M. Wanless.
\href{https://users.monash.edu.au/~iwanless/papers/BlackburnPLS.pdf}{A partial latin squares problem posed by Blackburn}.
\emph{Bull. Inst. Combin. Appl.} 42 (2004), 76--80.
\end{thebibliography}
\end{document}